\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,70,92}
\usepackage[hidelinks]{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Differential independence of weighted divisor series with primitive characters},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}

\newcommand{\A}{\mathcal A}
\newcommand{\K}{\mathcal K}
\newcommand{\B}{\mathcal B}
\newcommand{\W}{\mathbf w}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}

\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\lcm}{lcm}
\allowdisplaybreaks[1]
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the twenty-fourth paper in the series \emph{Complex Geometry of Integers}.}
\title[Independence of divisor series with characters]{Differential independence of weighted divisor series with primitive characters}
\subjclass[2020]{Primary 11M41, 12H05. Secondary 11A25, 30B40, 34E05}
\keywords{Dirichlet characters, higher divisor functions, differential algebraic independence, meromorphic germs, natural boundary, additive twists}
\begin{document}
\begin{abstract}
We consider ordinary generating series whose coefficients are Dirichlet
convolutions of at least two functions $n\mapsto\chi(n)n^w$, with
$\chi$ primitive and $w$ a nonnegative integer. In each convolution
the minimum weight is zero and the signs $\chi(-1)(-1)^w$ agree.
All distinct multisets of factors, positive integral dilations and
Euler derivative orders give algebraically independent functions over
the field of meromorphic germs at every point of the unit circle.
At every root of unity a nonzero polynomial in this family has a
nonzero leading radial term in powers and logarithms. The proof
recovers multiplicities from residues indexed by products of distinct
primes. A decomposition by greatest common divisors handles rotations
of arbitrary finite order. For trivial characters and even weights
we determine the full differential ideal of relations among additive
twists at a finite level.
\end{abstract}
\maketitle

\section{The family and the results}

\noindent\textbf{Four functions, one relation.}
Let $\tau(n)$ count the positive divisors of $n$ and put
\[
 F(q)=\sum_{n\ge1}\tau(n)q^n=\sum_{a,b\ge1}q^{ab},\qquad |q|<1.
\]
Which differential identities link $F(q)$, $F(-q)$, $F(q^2)$ and $F(q^4)$?
Adding the first two series counts each pair $(a,b)$ with even product twice.
At least one of $a$ and $b$ must be even. Each choice of an even factor
gives $F(q^2)$, and the overlap gives $F(q^4)$. Thus
\[
 F(q)+F(-q)=4F(q^2)-2F(q^4).
\]
This identity and its derivatives generate every polynomial differential
relation among the four functions over $\C(q)$. Indeed, eliminate $F(-q)$
and its derivatives. Theorem~\ref{main} shows that the three remaining
functions and all their Euler derivatives are algebraically independent.
This is the level~$4$ case of Theorem~\ref{ideal} with weights $(0,0)$.

\smallskip
\noindent
Let $\chi$ be a primitive Dirichlet character of conductor $c$, extended
by zero on nonunits. The character of conductor one has value one
on every integer. A label $\A$ is a multiset
\[
 \A=\{(\chi_i,w_i):1\le i\le\nu\},\qquad
 \nu\ge2,\qquad w_i\in\Z_{\ge0}.
\]
Write $c_i$ for the conductor of $\chi_i$. We impose the two conditions
\begin{equation}\label{normal}
 \min_i w_i=0,\qquad
 \chi_i(-1)(-1)^{w_i}=\eps_{\A}\quad\text{for all }i.
\end{equation}
Both the cardinality and the sign may vary from one label to the next.
For positive integers $d$ set
\begin{equation}\label{series}
 F_{\A,d}(q)=
 \sum_{n_1,\ldots,n_\nu\ge1}
       \left(\prod_i\chi_i(n_i)n_i^{w_i}\right)
       q^{d n_1\cdots n_\nu},\qquad D=q\frac{\dd}{\dd q}.
\end{equation}
For each fixed product $n$ there are at most $n^\nu$ tuples
and each summand before the power of $q$ has modulus at most
$n^{\max w_i}$. The series and all its derivatives converge normally
on compact subsets of $|q|<1$.

Let $\K_\eta$ be the field of meromorphic germs in a full neighbourhood
of $\eta$. An identity over this field is tested inside the disc near
$\eta$. Independence for an infinite family means independence for
every finite set of distinct labels.

\begin{theorem}\label{main}
For each $|\eta|=1$, the family
\begin{equation}\label{family}
    D^jF_{\A,d},\qquad \A\text{ satisfying \eqref{normal}},\quad
      d\ge1,\quad j\ge0,
\end{equation}
is algebraically independent over $\K_\eta$. If $\eta$ is a root of
unity and $Q$ is a nonzero polynomial in this labelled family over
$\K_\eta$, its value along $q=\eta\ee^{-z}$ satisfies
\begin{equation}\label{radial}
 Q^*(z)=z^\ell\left(A(\log z)+
        O\bigl(z(1+|\log z|)^b\bigr)\right)\qquad (z\downarrow0)
\end{equation}
for some $\ell\in\Z$, a nonzero $A\in\C[u]$ and an integer $b\ge0$.
\end{theorem}

\begin{corollary}\label{natural}
The functions $F_{\A,d}$ are jointly differentially algebraically
independent over $\C(q)$. Every rational expression over $\C(q)$
in \eqref{family} that depends on at least one indeterminate has the
unit circle as a natural boundary for meromorphic continuation.
\end{corollary}

The change to ordinary derivatives is triangular with diagonal $q^j$.
Adding $a\ge0$ to every weight amounts to applying $d^{-a}D^a$,
which accounts for the first normalization. The second condition
permits, for instance, $(1,0),(1,2),(\chi_3,1)$, where $\chi_3$ is
the nonprincipal character modulo three. With just one factor and
weight zero the series would be rational by periodicity.

In Section~\ref{sec:ideals} we allow additive twists on the product
$n_1\cdots n_\nu$. For trivial characters and even weights, prime
distribution identities and their derivatives generate the full ideal
at each level. The number of independent series at level $M$ for
one normalized weight multiset is
\[
  \sum_{d\mid M}\varphi\left(\prod_{p\mid M}
                         p^{\lfloor v_p(M/d)/\nu\rfloor}\right).
\]

\subsection*{Background}
With all weights zero and characters trivial, \eqref{series} generates
the number of ordered factorizations into $\nu$ parts. Hao
\cite{Hao} proves joint differential independence for these dilates
by separating factorial growth rates and establishes local independence
at roots of suitable prime orders. For two trivial characters and
weights $0,2a$ the coefficients are $\sigma_{2a}(n)$.
Hao \cite{Local} proves local independence on the circle and radial
nonvanishing to finite order at roots of unity for this odd-index
$q$-zeta family. Helminen \cite[Proposition~3.7]{Helminen} treats
the even-index divisor sums in a differential independence theorem
involving MacMahon's product. The logarithmic Euler derivative of
that product is the series with coefficients $\sigma_2(n)$.
Xing \cite[\S7]{Xing} uses products of two distinct primes to compare
coefficients of divisor sums.

Dorigoni and Kleinschmidt \cite{DK} study asymptotic expansions of
Lambert series at rational points on the boundary. Broadhurst
and Dorigoni \cite{BD} obtain resurgent expansions for divisor sums
twisted by characters. The product calculus for factorially divergent
series in Borinsky \cite{Borinsky} provides background for the
coefficient argument below.

The issue here is simultaneous separation of columns with different
conductors, different weights and repeated factors. After a factorial
normalization, many columns can have the same possible poles.
At a product of $\nu$ distinct primes, their residues give tensor
powers of multiplicity vectors. Interpolation on the integer simplex
separates those vectors. The action of finite rotations on the span
of \eqref{series} then transfers the radial statement from one to
every root of unity.

\section{Radial expansions at one}\label{sec:expansion}

Put $q=\ee^{-z}$, so $D=-\dd/\dd z$, and let $E=z\,\dd/\dd z$.
Write $e(x)=\exp(2\pi\ii x)$. Define
\[
 s=\nu-1,\quad L=d\prod_i c_i,\quad
 \lambda_\nu=-\frac{1}{(2\pi\ii)^\nu},\qquad
 P_{\A}(X)=\prod_i\prod_{a=1}^{w_i}(X+a).
\]
The dual arithmetic function and the constant used below are
\begin{align*}
 a_{\A}^*(m)&=\sum_{\ell_1\cdots\ell_\nu=m}
                    \prod_i\overline{\chi_i}(\ell_i)\ell_i^{-w_i},\\
 C_{\A}&=2^{\nu-1}\prod_i
       \frac{c_i^{w_i}\tau(\chi_i)}{(2\pi\ii)^{w_i+1}},\qquad
 \tau(\chi)=\sum_{a=1}^c\chi(a)e(a/c).
\end{align*}

\begin{lemma}\label{mellin}
There is a Laurent polynomial $J_{\A,d}(z,\log z)$ in $z$ with
polynomial dependence on $\log z$ such that
\begin{equation}\label{mellinexp}
 F_{\A,d}(\ee^{-z})\sim J_{\A,d}(z,\log z)
                       + C_{\A}P_{\A}(E)f_{\A,d}(z)
 \qquad(z\downarrow0),
\end{equation}
where $C_{\A}\ne0$ and $f=f_{\A,d}\in z\C[[z]]$ is given by
\begin{equation}\label{fn}
 [z^n]f=(n!)^s(\lambda_\nu L)^n
       \big(1-\eps_{\A}(-1)^n\big)
       \sum_{m\ge1}\frac{a_{\A}^*(m)}{m^{n+1}}
          \qquad(n\ge1).
\end{equation}
The expansion may be differentiated any fixed number of times.
\end{lemma}

\begin{proof}
For $\sigma>1+\max_i w_i$, Mellin inversion and absolute convergence
give
\[
 \frac{1}{2\pi\ii}\int_{\Re u=\sigma}
   \Gamma(u)d^{-u}z^{-u}\prod_i L(u-w_i,\chi_i)\,\dd u
      =F_{\A,d}(\ee^{-z}).
\]
The identity
\[
 L(u,\chi)=c^{-u}\sum_{a=1}^c\chi(a)\zeta(u,a/c)
\]
gives continuation and polynomial bounds for $|\Im u|\ge1$ in
any fixed vertical strip. In Euler--Maclaurin summation for
the Hurwitz zeta function one takes enough terms that the integral
remainder converges absolutely on the strip. Its prefactor is a
polynomial in $u$. Stirling's bound supplies exponential decay.
Shifting to $\Re u=-N-1/2$ gives the residues and an error
$O(z^{N+1/2})$. After $j$ derivatives the error is
$O_j(z^{N+1/2-j})$ since the integrand acquires a polynomial factor
and $z^{-j}$. The nonnegative poles give $J_{\A,d}$.

For $r\ge1$ and $0<x\le1$ the Hurwitz special value and the Fourier
series of the Bernoulli polynomial give
\[
 \zeta(-r,x)=\frac{r!}{(2\pi\ii)^{r+1}}
              \sum_{\ell\ne0}\frac{e(\ell x)}{\ell^{r+1}}
\]
by \cite[\S\S24.8, 25.11]{DLMF}. For primitive $\chi$ the finite sum
$\sum_{a=1}^c\chi(a)e(\ell a/c)$ equals
$\overline{\chi}(\ell)\tau(\chi)$. For a unit frequency this follows
by substitution. If $g=(\ell,c)>1$, primitivity supplies a unit
congruent to $1$ modulo $c/g$ on which $\chi$ is nontrivial. Otherwise
$\chi$ would factor through the surjection on unit groups.
Multiplication by this unit forces the sum to vanish. Finite Parseval
now gives $|\tau(\chi)|^2=c$, also valid for $c=1$. Consequently
\[
 L(-r,\chi)=\frac{c^r r!\,\tau(\chi)}{(2\pi\ii)^{r+1}}
       \sum_{\ell\ne0}\frac{\overline{\chi}(\ell)}{\ell^{r+1}} .
\]
At $u=-n$, $n\ge1$, substitute $r=n+w_i$ in each factor.
Combining the two signs of $\ell$ gives the same multiplier
$1-\eps_{\A}(-1)^n$ each time. Its $\nu$th power is
$2^{\nu-1}$ times itself. The residue $(-1)^n/n!$ of $\Gamma$ and
$\prod_i(n+w_i)!/n!=(n!)^sP_{\A}(n)$ yield \eqref{fn}.
\end{proof}

\begin{remark}
For mixed signs the negative integer residues all vanish.
There can be differential equations in this case. For two trivial
characters of weights $0,1$ one has $(1-E_2)/24$ at $d=1$.
Ramanujan's equations \cite{Ramanujan} put all its Euler derivatives
in $\C(E_2,E_4,E_6)$, a field of transcendence degree at most three
over $\C$. Thus a theorem covering all choices of signs would be false.
\end{remark}

\section{Separation of multiplicities}\label{sec:poles}

For a fixed $s\ge1$ define
\[
 \B_s\left(\sum_{n\ge0}u_n z^n\right)
     =\sum_{n\ge0}\frac{u_n}{(n!)^s}\xi^n,\qquad
 T_s=z(E+1)^s.
\]
The coefficient at $z^{n+1}$ of $T_s f$ is $(n+1)^s[z^n]f$.
Thus $\B_s(T_s^j f)=\xi^j\B_s f$. With $t_m=\lambda_\nu L\xi/m$,
\eqref{fn} becomes
\begin{equation}\label{borel}
 \B_s f_{\A,d}=\sum_{m\ge1}\frac{a_{\A}^*(m)}{m}
       \left(\frac{t_m}{1-t_m}+\eps_{\A}\frac{t_m}{1+t_m}\right).
\end{equation}
This is meromorphic on the plane. On each compact set the tail is
normally convergent by
$\sum_{m\ge1}|a_{\A}^*(m)|/m^2\le\zeta(2)^\nu$.
The possible poles are simple and occur in pairs
$\pm m/(\lambda_\nu L)$. At the point with the plus sign the residue
is $-a_{\A}^*(m)/(\lambda_\nu L)$, with zero denoting a removable
singularity.

\begin{lemma}\label{residuerank}
Fix $\nu$. For any finite set of distinct triples $(\A,d,j)$, with
$|\A|=\nu$ and $j\ge0$, the residue vectors of
$\xi^j\B_{\nu-1} f_{\A,d}$ are linearly independent over $\C$.
It suffices to use the poles with the plus sign.
\end{lemma}

\begin{proof}
Suppose a nonzero linear combination has zero residues at all those
points. Take the largest $L$ among its terms with nonzero coefficient.
Choose $m=p_1\cdots p_\nu$ with distinct primes avoiding every
scale and conductor in the combination. A smaller scale $L'$ could
contribute at $m/(\lambda_\nu L)$ only if $mL'=m'L$ for some
integer $m'$. Coprimality of $m$ and $L$ would imply $L\mid L'$.
Thus we obtain a relation among just the terms at scale $L$.
Absorbing nonzero constants depending on the column, their entries are
\begin{equation}\label{column}
  m^j a_{\A}^*(m)=\prod_{b=1}^{\nu}
           \left(\sum_{i=1}^\nu
             \overline{\chi_i}(p_b)\,p_b^{j-w_i}\right).
\end{equation}
Indeed each prime may be assigned independently to one of the factors.

Take a common multiple $N$ of all conductors. Prescribe independently
$p_b\equiv a_b\bmod N$ for units $a_b$. Dirichlet's theorem gives
infinitely many choices in each class after any finite exclusions.
For fixed classes the relation is an identity of Laurent polynomials
in the $p_b$, by varying one prime at a time. We may compare all
powers and then use character orthogonality separately in each $a_b$.
Two primitive characters inducing the same character on
$(\Z/N\Z)^\times$ coincide. Indeed, in each prime power component the
smallest quotient through which the character factors is unique, and
their product recovers its conductor.

Let $u$ range over the finitely many types
$(\overline{\chi_i},j-w_i)$ and write $x_u$ for their multiplicities
in a column. The coefficients just compared are those of
$x^{\otimes\nu}$. These tensor powers are independent for distinct
nonnegative integer vectors with $\sum_u x_u=\nu$. For a fixed target
vector $y$ the homogeneous polynomial
\[
 I_y(x)=\prod_u\frac{1}{y_u!}
       \prod_{r=0}^{y_u-1}\left(x_u-\frac{r}{\nu}\sum_v x_v\right)
\]
is a linear functional of $x^{\otimes\nu}$. On the specified vectors
it takes the value $\prod_u\binom{x_u}{y_u}=\ind_{x=y}$.
Finally the largest second coordinate among types of positive
multiplicity is $j$, by \eqref{normal}. Hence $x$ recovers all weights
and characters, and then $d=L/\prod_i c_i$. Every coefficient at
the largest scale must vanish, a contradiction.
\end{proof}

\section{A coefficient argument for all derivative orders}

Let $\K$ be the field of convergent Laurent series at $z=0$.
The following lemma allows several different factorial growth rates
in the same polynomial.

\begin{lemma}\label{growth}
Suppose finitely many $g_i\in\C[[z]]$ satisfy, for $n\to\infty$,
\begin{equation}\label{growthlaw}
 [z^n]g_i=(n!)^{s_i} b_i^n
   \left(A_i+(-1)^n B_i+O(\theta_i^n)\right),
\end{equation}
where $s_i$ are positive integers, $b_i\ne0$, $0<\theta_i<1$.
For fixed $s_i$ assume that equal moduli of $b_i$ imply equal $b_i$.
For each fixed pair $(s_i,b_i)$ assume that the columns
$(A_i,B_i)^{\mathsf t}$ are linearly independent.
Then the series $E^r g_i$ with $0\le r<s_i$ are algebraically
independent over $\K$.
\end{lemma}

\begin{proof}
Write $h_{ir}=E^r g_i$. Suppose $Q(\mathbf h)=0$ with $Q$ of
least total degree among nonzero relations over $\K$. Multiply
by a power of $z$ to make its coefficients convergent power series.
For every variable actually used,
\[
 Q_{ir}=(\partial_{ir}Q)(\mathbf h)\ne0,\qquad
 k_{ir}=\ord_z Q_{ir}\ge0,
\]
by minimality and characteristic zero. Among these variables maximize
first $s_i$ and then $|b_i|$. Write $(s,b)$ for the resulting pair
and $I$ for the indices $(i,r)$ in this group. Set
\[
 H=\max_{(i,r)\in I}(r-sk_{ir}).
\]
All maximizing indices have the same $r$ by reduction modulo $s$,
hence the same $k_{ir}=k$.

In each monomial count the convergent coefficient as one factor,
and let $B$ bound the number of factors. There is an integer $A\ge0$
such that every factor has coefficient of degree $m$ bounded by
\[
 C(m!)^s |b|^m(m+1)^A.
\]
A smaller factorial power absorbs any fixed exponential, and
convergent coefficients have at most exponential growth.
Fix $K$ larger than every $k_{ir}$, with $B(A+1)-sK<H$.
For $n>2K$, terms in the product with all indices $\le n-K$
have factorial product at most $(n-K)!\,K!$ before taking the
$s$th power. Indeed, transferring a unit from a smaller positive
index to a larger one increases this product until the upper bound
is attained, and the remaining indices have sum $K$.
There are at most $(n+1)^B$ terms. Their total after division by
$(n!)^s|b|^n$ is $O_K(n^{B(A+1)-sK})$.

In each remaining term a unique factor carries index $n-l$ with
$0\le l<K$. If this is a convergent coefficient or a series from a
smaller group its contribution is negligible to every power of $n$
on the same scale. Counting the choices of a large factor in the
leading group gives exactly the partial derivatives. Thus
\[
 0=\sum_{(i,r)\in I}\sum_{l<K}[z^l]Q_{ir}\,[z^{n-l}]h_{ir}
        +o\left((n!)^s|b|^n n^H\right).
\]
For each fixed $l$ the factorial quotient contributes
$n^{-sl}(1+O_K(1/n))$, and $E^r$ contributes $(n-l)^r$.
After division by $(n!)^s b^n n^H$ only the maximizing indices at
$l=k$ survive. The two parity limits give
\[
  \sum_{i:\,(i,r)\ {\rm maximizing}}
    [z^k]Q_{ir}\,b^{-k}\left(A_i\pm(-1)^k B_i\right)=0.
\]
The assumed column independence forces each displayed leading
coefficient to vanish, a contradiction.
\end{proof}

\begin{proposition}\label{formal}
All ordinary derivatives of the formal series $f_{\A,d}$ are
algebraically independent over $\K$.
\end{proposition}
\begin{proof}
Take a finite family and fix a value of $s=\nu-1$ within it.
For each label choose $J$ so that $s(J+1)-1$ is at least the
largest derivative order needed for that label. Form the columns
$T_s^j f_{\A,d}$ for $0\le j\le J$.
In the finite-dimensional space of coefficient vectors for their
linear combinations, take successive kernels of the residue pairs
of their $\B_s$ transforms, in order of increasing modulus of the
possible poles. More explicitly, begin with the full space and at
each radius restrict the two residue functionals to the current
space. Keep a basis of a complement to their common kernel and
continue with that kernel. The set of radii is locally finite.
The intersection of the kernels is zero by Lemma~\ref{residuerank},
so finite dimensionality makes this process terminate.

The retained vectors define an invertible constant change of columns
to series $g_i$. At the first radius having a pole for $g_i$, the
only possible poles are $\alpha$ and $-\alpha$, with $\alpha$ on
the ray $1/\lambda_\nu$ times the positive real axis. Subtract the
two principal parts of $\B_s g_i$ and use Cauchy's estimate on a
slightly larger circle before the next possible pole. This yields
\eqref{growthlaw} with $b_i=1/\alpha$ and
\[
 A_i=-\alpha^{-1}\Res_{\xi=\alpha}\B_s g_i,\qquad
 B_i=\alpha^{-1}\Res_{\xi=-\alpha}\B_s g_i.
\]
The two rows are nonzero scalar multiples of the chosen residue
rows, so their columns at each radius are independent.

Doing this at every $s$ and applying Lemma~\ref{growth} proves
independence of the $E^r g_i$ for $0\le r<s_i$. Undoing the constant
changes gives independence of $E^r T_s^j f_{\A,d}$ in the same ranges.
As a differential operator $E^r T_s^j$ has order $sj+r$ with highest
coefficient $z^{(s+1)j+r}$. Those orders run through the full
interval from zero to $s(J+1)-1$ for each label. The resulting
triangular change over $\K$ is invertible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} at $\eta=1$]
Under $q=\ee^{-z}$ the coefficient field $\K_1$ is identified with
$\K$. Treat $\log z$ as an indeterminate $u$, differentiated by
$u'=1/z$. In the expansion of $D^j F_{\A,d}$ the largest derivative
of $f_{\A,d}$ has order $j+\deg P_{\A}$ and coefficient
$(-1)^j C_{\A} z^{\deg P_{\A}}$. All lower terms are linear in lower
derivatives or belong to $\K[u]$. Hence substitution into a nonzero
polynomial remains injective as a formal polynomial substitution.
Indeed, for each label one can adjoin the derivatives of orders
below $\deg P_{\A}$ and use a triangular affine change, filling in
all intermediate orders.

After evaluation on the formal series, some coefficient of a power
of $u$ is nonzero by Proposition~\ref{formal}. The result belongs
to $\C((z))[u]$ and has a least power $z^\ell$ with nonzero
polynomial coefficient $A(u)$. Lemma~\ref{mellin} gives the expansion
through any prescribed order under the finite products and
derivatives in use. Truncating past $\ell+1$ proves \eqref{radial}.
The leading polynomial dominates the error for small positive $z$.
\end{proof}

\section{Rotations and the unit circle}\label{sec:rotation}

Write $R_\eta f(q)=f(\eta q)$ and let $V$ be the complex linear
span of \eqref{series}. We first describe the separation at a prime
order and then give a decomposition valid at every order.

\subsection{Prime order away from the conductors}
Let $P$ be an odd prime, $\eta=e(a/P)$ with $P\nmid a$, and assume
$P\nmid d\prod_i c_i$. For $P\nmid n$ expand
\[
 e(adn/P)=\sum_{\psi\bmod P} b_\psi\psi(n),\qquad
 b_\psi=\frac{1}{P-1}\sum_{x=1}^{P-1}e(adx/P)\overline{\psi(x)}.
\]
Here $b_{\rm pr}=-1/(P-1)$ for the principal character and
$|b_\psi|=\sqrt P/(P-1)$ for every nonprincipal $\psi$.
Let $F^{[P]}$ be the part of $F_{\A,d}$ with $P\mid n_1\cdots n_\nu$.
Inclusion and exclusion give
\[
 F^{[P]}=\sum_{\varnothing\ne S\subseteq\{1,\ldots,\nu\}}
 (-1)^{|S|+1}\left(\prod_{i\in S}\chi_i(P)P^{w_i}\right)
 F_{\A,dP^{|S|}}.
\]
Writing $\A\psi=\{(\chi_i\psi,w_i)\}_i$, we obtain
\begin{equation}\label{prime}
 R_\eta F_{\A,d}=b_{\rm pr}F_{\A,d}+(1-b_{\rm pr})F^{[P]}
                    +\sum_{\psi\ne{\rm pr}}b_\psi F_{\A\psi,d}.
\end{equation}
For each nonprincipal $\psi$, coprime conductors give primitive
characters $\chi_i\psi$ of conductor $c_iP$ by the Chinese remainder
theorem. Their common sign becomes $\eps_\A\psi(-1)$.
Each new multiset uniquely determines $\psi$ from the component at
$P$ and then determines the original multiset. Thus among any finite
number of original labels satisfying the coprimality assumption,
every row in \eqref{prime} has a nonzero entry in a column used by
no other row. The rows have full rank, including after applying
$D^j$, since rotations commute with $D$.

\subsection{Arbitrary order}
\begin{lemma}\label{rotation}
If $\eta$ is any root of unity then $R_\eta V=V$.
\end{lemma}
\begin{proof}
Write $\eta=e(a/C)$. For each $i$ split the summation in
\eqref{series} by $g_i=(n_i,C)$ and put $n_i=g_i m_i$.
On a fixed part write $G=\prod_i g_i$ and
\[
 (m_i,C/g_i)=1,\qquad c=C/(C,dG),\qquad
 \gamma=adG/(C,dG).
\]
We may discard parts with $\prod_i\chi_i(g_i)=0$.
The integer $c$ divides each $C/g_i$ since $g_i\mid(C,dG)$.
The phase is $e(\gamma\prod_i m_i/c)$. On the units modulo $c$
expand $e(\gamma x/c)$ in the characters $\psi\bmod c$, including
the one character when $c=1$. Each term multiplies all the factors
by the same character $\psi$.

Let $\theta_i$ be the primitive character inducing the character
$\chi_i\psi$ on units modulo $\lcm(c_i,c)$, and let $S_i$ be the
set of primes dividing $\lcm(c_i,C/g_i)$. On all positive integers
$m$ we have
\[
 \chi_i(m)\psi(m)\ind_{(m,C/g_i)=1}
       =\theta_i(m)\prod_{p\in S_i}(1-\ind_{p\mid m}).
\]
This equality retains every required zero even when conductors drop
in forming the product. The signs of the new factors are
$\eps_\A\psi(-1)$ and the weights are unchanged.

Expand the products on the right. For a subset of $S_i$ let $h_i$
be the product of its primes, taking $1$ for the empty subset.
Substitute $m_i=h_i l_i$ in that term. Apart from the Fourier
coefficient, the result is
\[
 \left(\prod_i\chi_i(g_i)g_i^{w_i}\mu(h_i)
               \theta_i(h_i)h_i^{w_i}\right)
          F_{\{(\theta_i,w_i)\}_i,\,dG\prod_i h_i}.
\]
All sums outside the defining series are finite. This gives
$R_\eta V\subseteq V$ and the inverse rotation proves equality.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
The functions in \eqref{series} form a basis of $V$ by independence
at one. For any finite list of these functions the rows of
$R_\eta$ in this basis have finite support and full row rank by
Lemma~\ref{rotation}. Differentiating gives the same matrix separately
at each order. Independent linear forms in indeterminates can be
completed to an invertible linear substitution. Thus a nonzero
polynomial over $\K_\eta$ becomes a nonzero polynomial over $\K_1$
under $q\mapsto\eta q$ and the expansion of the rotated functions.
Applying the radial assertion at one proves it at $\eta$.

If a relation holds near any point of the circle, take representatives
of its coefficients on a connected neighbourhood and restrict to a
nearby root of unity on the circle within it. A nonzero coefficient
remains a nonzero germ by the identity theorem. This contradicts the
result at that root.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{natural}]
The first assertion follows from $\C(q)\subset\K_1$. Write the
rational expression as $A/B$ with $A,B$ polynomials over $\C(q)$.
The evaluated denominator is not identically zero by independence.
A meromorphic continuation with germ $H$ at a boundary point $\eta$
would give the local relation $A-HB=0$ after evaluation. By
Theorem~\ref{main} this must be the zero polynomial over $\K_\eta$.
Comparing any nonzero coefficient of $B$ then gives $H\in\C(q)$,
contrary to dependence on an indeterminate.
\end{proof}

\section{The ideal of additive distribution relations}\label{sec:ideals}

For two factors of weights $(0,w)$, the distribution identity and
the elimination of redundant phases appear in the coefficient test
of Hao~\cite[\S2, Lemma~2.1, Eq.~(2.2)]{Prefixes}. For even weights
we extend this elimination to any number of factors and use
Theorem~\ref{main} to show that the linear identities generate
the entire differential ideal.

Fix an unordered multiset $\W=(w_1,\ldots,w_\nu)$ of nonnegative
even weights, with $\nu\ge2$ and $\min_i w_i=0$. Take trivial characters
and introduce the phase on the product before dilation,
\[
 G_{\W,d,\alpha}(q)=\sum_{n_i\ge1}
     \left(\prod_i n_i^{w_i}\right)
       e(\alpha n_1\cdots n_\nu)q^{d n_1\cdots n_\nu}.
\]
For $M\ge1$ the full level consists of the labels
\begin{equation}\label{level}
 d\mid M,\qquad c_d=\prod_{p\mid M}p^{\lfloor v_p(M/d)/\nu\rfloor},
 \qquad \alpha\in c_d^{-1}\Z/\Z .
\end{equation}
Equivalently $d\,\ord(\alpha)^\nu$ divides $M$, where $\ord$ denotes
additive order. Write $e_b$ for the elementary symmetric polynomial
of degree $b$.

Take the differential polynomial ring over $K=\C(q)$ or any
$K=\K_\eta$ with $|\eta|=1$, with one indeterminate $X_{d,\alpha}$
for each label in \eqref{level}. Here $D$ acts on $K$ by
$q\,\dd/\dd q$, and its successive applications to the indeterminates
are algebraically free variables before evaluation. We suppress $\W$
in subscripts for a fixed multiset.

\begin{theorem}\label{ideal}
The kernel of evaluation $X_{d,\alpha}\mapsto G_{\W,d,\alpha}$ is
generated as a differential ideal by the linear forms
\begin{equation}\label{distribution}
 \sum_{a=0}^{p-1}X_{d,\alpha+a/p}
  -p\sum_{b=1}^\nu(-1)^{b+1}
     e_b(p^{w_1},\ldots,p^{w_\nu})X_{p^b d,p^b\alpha},
      \qquad p\mid c_d,\quad p\text{ prime}.
\end{equation}
The quotient is a differential polynomial ring on
\begin{equation}\label{rank}
 R_\nu(M)=\sum_{d\mid M}\varphi(c_d)
\end{equation}
generators. For any finite collection of distinct normalized
weight multisets, each with its own full level, the union of these
generators of the ideals suffices for the joint kernel.
\end{theorem}

\begin{proof}
The sum on the left of the distribution identity filters the terms
with $p\mid n_1\cdots n_\nu$ and multiplies them by $p$.
Requiring divisibility by $p$ in a chosen set of $b$ factors
multiplies the phase and dilation by $p^b$ and supplies the product
of the corresponding $p^{w_i}$. Inclusion and exclusion over these
sets give \eqref{distribution}. Since $p\mid c_d$ we have
$p^\nu d\mid M$. The permitted exponent of $p$ in $c_{p^bd}$ drops
by at most one, while the denominator of $p^b\alpha$ loses at
least one power of $p$ if divisible by $p$. Thus all labels stay
in the level.

Write $\alpha$ uniquely as a sum of its prime components
$h_p/p^a$ modulo one, with $p^a\parallel c_d$ and
$0\le h_p<p^a$. Retain the labels for which $h_p<\varphi(p^a)$
at every prime. If this fails at $p$, the first sum in
\eqref{distribution} runs through the $p$ representatives in one
class modulo $p^{a-1}$ in the $p$-component, keeping all other
components fixed. Exactly one representative fails the inequality,
and its coefficient is one. Solving for this variable gives
same-dilation terms with fewer failed inequalities and terms with
larger dilation. The process terminates since $d\mid M$.
It expresses every variable and all its derivatives in terms of
the $R_\nu(M)$ retained variables and their derivatives, modulo
the proposed ideal.

For the reverse bound fix $d$. For every primitive $\chi$ with
conductor dividing $c_d$, use this same character in every factor
of \eqref{series}, with the weights $\W$. The resulting multiplier is
$\chi(n_1\cdots n_\nu)$. Since $\chi$ is periodic modulo $c_d$,
finite additive Fourier inversion expresses this series as a
constant linear combination of $G_{\W,d,\alpha}$ at the given
$d$. There are exactly $\varphi(c_d)$ such primitive characters,
by uniqueness of the primitive source for every character on the
unit group. This count concerns their restrictions to units.
Fourier inversion uses their actual values on all residues.

These series satisfy \eqref{normal}, and different triples
$(\W,d,\chi)$ give distinct labels in Theorem~\ref{main}.
They and all their derivatives are jointly independent over $K$.
For a fixed weight multiset the square constant matrix expressing
these $R_\nu(M)$ functions in terms of the retained functions must
therefore be invertible. Applying the same matrix at every order
proves independence of the retained variables after evaluation,
jointly for all the weight multisets. Reduction of any relation
now leaves the zero polynomial. This proves both assertions.
\end{proof}

The rank in \eqref{rank} is multiplicative. For $a=k\nu+r$ with
$0\le r<\nu$, summing the local totients gives
\[
 R_\nu(p^a)=
 \begin{cases}
 a+1,& k=0,\\
 p^{k-1}\big((r+1)p+\nu-r-1\big),&k\ge1 .
 \end{cases}
\]
Indeed for $k\ge1$ the sum is
$\nu\sum_{j=0}^{k-1}\varphi(p^j)+(r+1)\varphi(p^k)$.

\begin{corollary}\label{subset}
For a finite selection of such phase labels, embed the labels for each
weight multiset in a common full level. Reduce their variables to the
retained coordinates above. All relations on the selection are generated
by the constant linear dependencies of the resulting coordinate vectors
and their derivatives.
\end{corollary}
\begin{proof}
Choose a basis among the coordinate vectors. Its linear forms in
the retained variables extend to a linear change of coordinates.
They remain independent together with all their derivatives after
evaluation. Every omitted vector is a constant combination of
this basis, giving the asserted generators.
\end{proof}

For example, with weights $(0,0,2)$ at level $8$ there are five
labels and $R_3(8)=4$. Their one generating identity is
\[
 G_{1,0}+G_{1,1/2}=12G_{2,0}-18G_{4,0}+8G_{8,0}.
\]
The explicit ideal in Theorem~\ref{ideal} concerns the trivial
characters and even normalized weights. For general character
labels satisfying \eqref{normal}, Lemma~\ref{rotation} still reduces
any finite list of rational additive twists to a finite matrix of
constant coefficients. Indeed one may rotate by $e(\alpha/d)$.
The same basis argument gives the relations from that matrix.
The argument makes no assertion about special values at fixed
interior points.

\section*{Computational supplement}
The script \texttt{anc/check\_four.py} verifies the opening identity
through degree $768$ over the integers. The script \texttt{anc/check.py}
checks sample residue matrices, rotation identities and distribution
relations. Both scripts use the Python standard library. Their outputs
are in \texttt{anc/check\_four.txt} and \texttt{anc/check.txt}.
The independence assertions rely on the proofs above.

\newpage
\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on differential independence of weighted divisor series with primitive characters in the series Complex Geometry of Integers.

OpenAI's ChatGPT and Codex assisted with the mathematical arguments, finite computations and preparation of the English manuscript. Their contributions included the opening example and checks of the residue matrices, rotation identities and distribution relations. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}